\documentclass{amsart}
\usepackage[margin=1.02in]{geometry}
\usepackage{cmap}
\usepackage{xcolor}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}

\title[Density-one Zsigmondy-type theorem]{A Density-One Zsigmondy-Type Theorem for Shifted Exponential Sequences}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{19 December 2026 \quad Version 2\quad DOI \href{https://doi.org/10.5281/zenodo.25426224}{10.5281/zenodo.25426224}}

\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={A Density-One Zsigmondy-Type Theorem},pdfauthor={C. M. Hong}}

\begin{document}

\begin{abstract}
Let $a\ge2$ and let $c,d$ be coprime positive integers such that $a$ and $c/d$ are multiplicatively independent.  Put $Q_n=ca^n-d$ and
\[
\Lambda_a(n)=\lcm_{1\le j\le n}(a^j-1),\qquad
D_n=\gcd\bigl(|Q_n|,\Lambda_a(n)\bigr).
\]
We prove
\[
\sum_{n\le N}\log D_n=o(N^2).
\]
Consequently, for every $\varepsilon>0$,
\[
D_n\le e^{\varepsilon n}
\]
outside a set of natural density zero.  The divisor $D_n$ is exactly the part of $Q_n$, away from the fixed primes dividing $a$, formed from prime-power layers that have already appeared at earlier indices.  This gives a density-one Zsigmondy-type statement: almost all logarithmic mass of $Q_n$ is carried by new prime-power layers: if $P_n$ denotes their product with multiplicity, then for every $\eta>0$,
\[
P_n\ge a^{(1-\eta)n}
\]
outside a density-zero set, and
\[
\sum_{n\le N}\log P_n=\frac{\log a}{2}N^2+o(N^2).
\]
The proof combines a generalized gcd estimate of Corvaja--Zannier for multiplicatively independent $S$-units with an elementary amortized count by multiplicative order.  As an application we identify the complete inherited part of $2^n-3$ and obtain an exponential density-one strengthening of a natural lcm inequality.
\end{abstract}

\maketitle

\begin{center}
\end{center}

\section{Introduction}

Classical primitive-divisor theory is especially strong for divisibility sequences such as $A^n-B^n$.  Bang--Zsigmondy theory gives primitive prime divisors apart from the classical exceptional cases, and Schinzel extended this circle of ideas to algebraic number fields; see \cite{Zsigmondy1892,Schinzel1974}.  Lucas and Lehmer sequences admit still more refined primitive-divisor results \cite{BHV2001}.  A genuinely shifted exponential
\[
ca^n-d
\]
does not have the same divisibility structure, so one should not expect the same pointwise theory.

Two neighbouring viewpoints make the question natural.  First, $Q_n$ satisfies $Q_{n+2}=(a+1)Q_{n+1}-aQ_n$, so it is a non-degenerate binary linear recurrence with characteristic roots $a$ and $1$.  It is not a divisibility sequence, however, and no comparable Zsigmondy-type theorem appears to be known for such recurrences in general; the unconditional results concern instead the size of the largest prime factor (see \cite{Stewart2023} and the references there, and \cite{EPSW2003} for background).  Second, in arithmetic dynamics $Q_n=\varphi^n(c)-d$ measures the orbit of $c$ under $\varphi(x)=ax$ against the target point $d$.  Primitive prime divisors along orbits have been studied extensively \cite{IngramSilverman2009,Silverman2013,GNT2013,BIJMST2019,Matsuzawa2020}.  That literature provides unconditional results for important classes of maps of degree at least $2$, together with broader results conditional on the $abc$ conjecture or on Vojta's conjecture; these results do not cover the degree-one sequences considered here, whose heights grow only linearly along orbits.  The present note gives an unconditional density-one statement in this degree-one setting for prime-power layers, and reduces the corresponding statement for primes to an explicit $\ell$-adic hypothesis (Section~\ref{sec:primes}).

This note studies a weaker but robust notion of novelty.  An old prime may recur, but if its exponent increases then the additional prime-power layers are counted as new.  For example,
\[
2^7-3=125=5^3,
\]
while $5\mid 2^3-3$: the prime $5$ is old at $n=7$, but the layers $5^2$ and $5^3$ are new.

Fix throughout an integer $a\ge2$ and coprime positive integers $c,d$, and assume that $a$ and $c/d$ are multiplicatively independent.  Set
\begin{equation}\label{eq:Qdef}
Q_n=ca^n-d\qquad(n\ge0),
\end{equation}
and for $n\ge1$ define
\begin{equation}\label{eq:LambdaDn}
\Lambda_a(n)=\lcm_{1\le j\le n}(a^j-1),
\qquad
D_n=\gcd\bigl(|Q_n|,\Lambda_a(n)\bigr).
\end{equation}
The independence assumption implies $Q_n\ne0$ for every $n$.

Our main estimate is the following.

\begin{theorem}[Inherited prime-power mass]\label{thm:main}
Under the hypotheses above,
\begin{equation}\label{eq:oldmass}
\sum_{1\le n\le N}\log D_n=o(N^2).
\end{equation}
Equivalently, for every $\varepsilon>0$,
\begin{equation}\label{eq:pointwiseD}
\#\{n\le N:D_n>e^{\varepsilon n}\}=o(N).
\end{equation}
\end{theorem}

The arithmetic meaning of $D_n$ is exact.  If $q=\ell^e\mid Q_n$ with $\ell\nmid a$, then $q$ has appeared at an earlier index if and only if
\[
\ord_q(a)\le n.
\]
Thus $D_n$ is precisely the old non-base prime-power part of $Q_n$; see Lemma~\ref{lem:inherited}.  Theorem~\ref{thm:main} therefore says that inherited layers carry subquadratic total logarithmic mass.

Let $B_n$ denote the part of $Q_n$ supported on primes dividing $a$.  This is uniformly bounded, and if
\[
|Q_n|=B_nD_nP_n,
\]
then $P_n$ is exactly the product of the new non-base prime-power layers, counted by their exponent increments.  The theorem immediately gives the following more intuitive formulation.

\begin{corollary}[Large new part]\label{cor:newpart}
For every $\eta>0$,
\begin{equation}\label{eq:newpointwise}
P_n\ge a^{(1-\eta)n}
\end{equation}
outside a set of natural density zero.  Moreover,
\begin{equation}\label{eq:newmass}
\sum_{n\le N}\log P_n
=\frac{\log a}{2}N^2+o(N^2).
\end{equation}
Every prime-power layer contributing to $P_n$ satisfies $\ord_q(a)>n$.
\end{corollary}

The proof is short once the correct gcd is isolated.  If a prime-power layer $q$ occurs anywhere in the sequence and
\[
r=\ord_q(a),
\]
then already a single occurrence implies
\begin{equation}\label{eq:keycontainment}
q\mid H_r,
\qquad
H_r:=\gcd(a^r-1,c^r-d^r).
\end{equation}
Corvaja and Zannier's generalized gcd estimate for multiplicatively independent $S$-units implies
\begin{equation}\label{eq:gcdsmallintro}
\log H_r=o(r).
\end{equation}
All occurrence indices of a layer of order $r$ lie in one residue class modulo $r$.  Summing their logarithmic weights over $r$ then gives \eqref{eq:oldmass}.

The use of the Subspace Theorem is concentrated entirely in \eqref{eq:gcdsmallintro}; the conversion from that estimate to Theorem~\ref{thm:main} is elementary.  This places the result near, but not inside, several established lines of work.  Luca proved broad exponential gcd bounds for quantities close to $S$-units \cite{Luca2005}.  Silverman developed generalized gcds in a geometric framework \cite{Silverman2005}.  J\"arviniemi and Ter\"av\"ainen study compositeness and almost-primality in shifted exponentials $a^n-b$ under analytic hypotheses \cite{JarviniemiTeravainen2023}, while Stewart obtains effective information on large prime factors of binary recurrences \cite{Stewart2023}.  Recent work of Nguyen-Dang studies the internal structure of $\gcd(a^n-1,b^n-1)$ itself \cite{NguyenDang2026}.  None of these statements is the density-one inherited-layer estimate proved here, but they provide the closest surrounding context.

The estimate is ineffective, because the $S$-unit input is ineffective.  In particular, the argument gives no explicit rate in \eqref{eq:pointwiseD} and does not rule out an infinite density-zero exceptional set.

\section{Inherited layers}

We first dispose of the fixed primes dividing the base.

\begin{lemma}[Base-prime part]\label{lem:basepart}
Let
\[
B_n=\prod_{\ell\mid a}\ell^{v_\ell(Q_n)}.
\]
Then $B_n$ is bounded uniformly in $n$.
\end{lemma}

\begin{proof}
Fix $\ell\mid a$.  If $\ell\nmid d$, then $Q_n\equiv-d\not\equiv0\pmod\ell$.  If $\ell\mid d$, then $\ell\nmid c$ because $(c,d)=1$.  Writing
\[
t=v_\ell(d),\qquad h=v_\ell(a),
\]
we have $v_\ell(ca^n)>t$ once $nh>t$, and hence
\[
v_\ell(ca^n-d)=t.
\]
Only finitely many smaller $n$ remain.  Multiplying over $\ell\mid a$ proves the claim.
\end{proof}

For $\ell\nmid a$, call the layer $\ell^e$ \emph{old at $n$} if it divides $Q_m$ for some $0\le m<n$, and \emph{new at $n$} otherwise.

\begin{lemma}[Inherited-divisor identity]\label{lem:inherited}
Let $n\ge1$ and let $q=\ell^e\mid Q_n$ with $\ell\nmid a$.  Then
\[
q\text{ is old at }n
\quad\Longleftrightarrow\quad
\ord_q(a)\le n.
\]
Consequently $D_n$ in \eqref{eq:LambdaDn} is exactly the product of the old non-base layers of $Q_n$, with their layer multiplicities.
\end{lemma}

\begin{proof}
Put $r=\ord_q(a)$.  First note that $(q,c)=1$: otherwise a prime dividing both $q$ and $c$ would also divide $d$.  If $q\mid Q_m$ for some $m<n$, then
\[
ca^m\equiv d\equiv ca^n\pmod q,
\]
so $a^{n-m}\equiv1\pmod q$.  Hence $r\mid n-m$ and $r\le n$.

Conversely, suppose $r\le n$.  If $r<n$, then $a^{n-r}\equiv a^n\pmod q$, so $q\mid Q_{n-r}$ with $n-r<n$.  If $r=n$, then $a^n\equiv1\pmod q$, and $q\mid Q_n$ gives $q\mid c-d=Q_0$.  Thus $q$ is old.

Finally, a prime power $q$ divides $\Lambda_a(n)$ exactly when $\ord_q(a)\le n$.  Comparing prime-power layers proves the last assertion.
\end{proof}

In particular, every new layer at $n$ has multiplicative order $>n$.  Equivalently, if for an integer $M$ we write
\[
M_{(a')}=\prod_{\ell\nmid a}\ell^{v_\ell(M)},
\]
then Lemma~\ref{lem:inherited} also gives the useful identity
\begin{equation}\label{eq:pairwisegcd}
D_n=
\left(
\lcm_{0\le m<n}\gcd(|Q_m|,|Q_n|)
\right)_{(a')}.
\end{equation}
Indeed, a non-base prime-power layer occurs in the lcm on the right exactly when it occurred at some earlier index.

\section{The gcd estimate and amortization}

We quote precisely the consequence of Corvaja--Zannier that is used.  Let $K$ be a number field and $M_K$ its places.  For $x>0$ write $\log^-x=\min\{0,\log x\}$.  Corollary~1, in particular inequality~(1.3), of \cite{CZ2005} gives the following form: if $\Gamma\subset\mathbf G_m^2(\overline{\mathbf Q})$ is finitely generated, then for every $\varepsilon>0$, all but finitely many multiplicatively independent pairs $(u,v)\in\Gamma$ satisfy
\begin{equation}\label{eq:CZquoted}
\sum_{\mu\in M_K}
\log^-\max\{|u-1|_\mu,|v-1|_\mu\}
> -\varepsilon\max\{h(u),h(v)\}.
\end{equation}
The same paper explains that this is the generalized-gcd form of its height theorem.  The integral prototype is the earlier estimate of Bugeaud--Corvaja--Zannier \cite{BCZ2003}.

\begin{proposition}[Order-class gcd]\label{prop:Hsmall}
Let
\[
H_r=\gcd(a^r-1,c^r-d^r).
\]
Then
\begin{equation}\label{eq:Hsmall}
\log H_r=o(r).
\end{equation}
\end{proposition}

\begin{proof}
Take
\[
u_r=a^r,\qquad v_r=(c/d)^r.
\]
These pairs lie in a fixed finitely generated subgroup of $\mathbf G_m^2(\mathbf Q)$ and are multiplicatively independent because $a$ and $c/d$ are.  Their heights are $O_{a,c,d}(r)$.

Let $S$ contain the archimedean place and the primes dividing $acd$.  No prime in $S$ divides $H_r$: primes dividing $a$ do not divide $a^r-1$, and a prime dividing $c$ or $d$ cannot divide $c^r-d^r$ because $(c,d)=1$.  For a prime $p\notin S$, the $p$-adic contribution to the left side of \eqref{eq:CZquoted} is
\[
-\min\{v_p(a^r-1),v_p(c^r-d^r)\}\log p.
\]
Hence the sum over $p\notin S$ is exactly $-\log H_r$.  Since all the remaining terms in \eqref{eq:CZquoted} are nonpositive, \eqref{eq:CZquoted} gives
\[
\log H_r\le \varepsilon\max\{h(u_r),h(v_r)\}
\]
for all sufficiently large $r$.  As $\varepsilon$ is arbitrary and the maximum height is $O(r)$, \eqref{eq:Hsmall} follows.
\end{proof}

The next observation is the elementary bridge from $H_r$ to layers of $Q_n$.

\begin{lemma}[One occurrence suffices]\label{lem:oneocc}
Suppose $q=\ell^e\mid Q_m$ with $\ell\nmid a$, and put $r=\ord_q(a)$.  Then
\[
q\mid H_r.
\]
Moreover, all indices $n$ for which $q\mid Q_n$ lie in a single residue class modulo $r$.
\end{lemma}

\begin{proof}
We have $q\mid a^r-1$.  Also $(q,c)=1$, and from $ca^m\equiv d\pmod q$, after raising to the $r$th power,
\[
c^ra^{mr}\equiv d^r\pmod q.
\]
Since $a^r\equiv1\pmod q$, this gives $q\mid c^r-d^r$ and hence $q\mid H_r$.

If $q$ occurs at $m$ and $n$, division of $ca^m\equiv ca^n\pmod q$ gives $a^{n-m}\equiv1\pmod q$, so $r\mid n-m$.
\end{proof}

For a fixed $r$, let $\mathcal L_r$ be the set of all non-base layers $\ell^e$ that occur at least once and satisfy $\ord_{\ell^e}(a)=r$.

\begin{lemma}[Layer weight]\label{lem:weight}
For every $r\ge1$,
\[
\sum_{\ell^e\in\mathcal L_r}\log\ell\le\log H_r.
\]
\end{lemma}

\begin{proof}
Every layer in $\mathcal L_r$ divides $H_r$ by Lemma~\ref{lem:oneocc}.  For a fixed prime $\ell$, let $e_{\max}$ be the largest exponent occurring among layers in $\mathcal L_r$.  There are at most $e_{\max}$ such layers at $\ell$, while $v_\ell(H_r)\ge e_{\max}$.  Their total weight is therefore at most $v_\ell(H_r)\log\ell$.  Sum over $\ell$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:inherited}, $\log D_n$ is the sum of $\log\ell$ over old non-base layers occurring at $n$.  Count these contributions by the order $r$ of the layer.  If such a layer is old at some $n\le N$, then Lemma~\ref{lem:inherited} gives $r\le n\le N$; hence only orders $r\le N$ occur.  A layer of order $r$ occurs at most $N/r+1$ times among $0\le n\le N$ by Lemma~\ref{lem:oneocc}.  Lemma~\ref{lem:weight} therefore gives
\begin{align*}
\sum_{n\le N}\log D_n
&\le
\sum_{r\le N}\left(\frac Nr+1\right)\log H_r\\
&=N\sum_{r\le N}\frac{\log H_r}{r}
+\sum_{r\le N}\log H_r.
\end{align*}
By Proposition~\ref{prop:Hsmall}, $\log H_r=o(r)$.  Hence
\[
\sum_{r\le N}\frac{\log H_r}{r}=o(N),
\qquad
\sum_{r\le N}\log H_r=o(N^2),
\]
which proves \eqref{eq:oldmass}.

For \eqref{eq:pointwiseD}, let
\[
E_\varepsilon(N)=\{n\le N:\log D_n>\varepsilon n\}.
\]
Then
\[
\varepsilon\sum_{n\in E_\varepsilon(N)}n=o(N^2).
\]
If $M=|E_\varepsilon(N)|$, the sum of $M$ distinct positive integers is at least $M(M+1)/2$.  Thus $M=o(N)$.

Conversely, suppose that \eqref{eq:pointwiseD} holds for every $\varepsilon>0$.  Since $D_n\le |Q_n|$ and $\log|Q_n|\le n\log a+O_{a,c,d}(1)$, for a fixed $\delta>0$ we may split the sum according to
\[
E_\delta(N)=\{n\le N:\log D_n>\delta n\}.
\]
Outside $E_\delta(N)$ the contribution is at most $\delta N(N+1)/2$, while on $E_\delta(N)$ it is $O(N\,|E_\delta(N)|)=o(N^2)$.  Therefore
\[
\limsup_{N\to\infty}\frac1{N^2}\sum_{n\le N}\log D_n\le\frac{\delta}{2}.
\]
Letting $\delta\downarrow0$ recovers \eqref{eq:oldmass}.  This proves the stated equivalence.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:newpart}]
For $\ell\nmid a$, compare the valuation of $Q_n$ with the largest valuation seen at earlier indices.  Lemma~\ref{lem:inherited} shows that the old contribution is precisely $D_n$, while Lemma~\ref{lem:basepart} accounts for the fixed base primes.  Hence
\[
|Q_n|=B_nD_nP_n.
\]
Since
\[
\log|Q_n|=n\log a+O_{a,c,d}(1)
\]
and $B_n$ is uniformly bounded, Theorem~\ref{thm:main} gives \eqref{eq:newpointwise} after choosing the parameter in \eqref{eq:pointwiseD} sufficiently small.  Summing the factorization and using \eqref{eq:oldmass} gives
\[
\sum_{n\le N}\log P_n
=
\sum_{n\le N}\log|Q_n|-o(N^2)
=
\frac{\log a}{2}N^2+o(N^2).
\]
The order assertion follows from Lemma~\ref{lem:inherited}.
\end{proof}

\section{The shifted sequence \texorpdfstring{$2^n-3$}{2 to the n minus 3}}

Identity \eqref{eq:pairwisegcd} expresses the inherited part of a general shifted exponential through pairwise gcds with earlier terms.  For $Q_n=2^n-3$ those gcds admit a particularly useful reparametrization, leading to the following concrete lcm.

For $n\ge3$ define
\begin{equation}\label{eq:Ln}
L_n=
\lcm_{1\le s<n/2}
\gcd(2^s-3,2^{n-s}-1).
\end{equation}
Each factor in the lcm divides $2^n-3$, because
\[
(2^n-3)-2^s(2^{n-s}-1)=2^s-3.
\]
The following identifies $L_n$ exactly.

\begin{proposition}\label{prop:Lidentity}
For every $n\ge3$,
\begin{equation}\label{eq:Lidentity}
L_n=
\gcd\!\left(2^n-3,\lcm_{1\le j\le n}(2^j-1)\right).
\end{equation}
Thus $L_n$ is exactly the inherited prime-power part of $2^n-3$.
\end{proposition}

\begin{proof}
Let $q=\ell^e\mid2^n-3$ and put $r=\ord_q(2)$.  Since $2^n-3$ is odd, $q$ is odd.  Also $r\ne n$, for otherwise $q$ would divide both $2^n-1$ and $2^n-3$, hence $q\mid2$.

If $q\mid L_n$, then for some $s<n/2$ we have $q\mid2^{n-s}-1$, so $r\mid n-s<n$.

Conversely suppose $r<n$.  In fact $r\nmid n$, by the same subtraction argument.  If $r>n/2$, take $m=r$.  If $r\le n/2$, take
\[
m=r\left\lfloor\frac nr\right\rfloor.
\]
Then $n/2<m<n$ and $r\mid m$.  Put $s=n-m$.  Thus $0<s<n/2$ and $q\mid2^{n-s}-1$.  Since $q\mid2^n-3$, the identity above gives $q\mid2^s-3$, so $q\mid L_n$.

Therefore, layer by layer,
\[
q\mid L_n
\quad\Longleftrightarrow\quad
r<n
\quad\Longleftrightarrow\quad
r\le n,
\]
which is exactly \eqref{eq:Lidentity}.
\end{proof}

\begin{corollary}[Exponential escape]\label{cor:2nminus3}
For every $\eta>0$,
\begin{equation}\label{eq:2n3pointwise}
\frac{2^n-3}{L_n}\ge2^{(1-\eta)n}
\end{equation}
outside a set of natural density zero.  Moreover,
\begin{equation}\label{eq:2n3mass}
\sum_{3\le n\le N}\log\frac{2^n-3}{L_n}
=\frac{\log2}{2}N^2+o(N^2).
\end{equation}
In particular $L_n<2^n-3$ for a density-one set of $n$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:main} and Corollary~\ref{cor:newpart} with $(a,c,d)=(2,1,3)$, and use Proposition~\ref{prop:Lidentity}.  There is no base-prime contribution because $2^n-3$ is odd.
\end{proof}

\begin{remark}[A fixed auxiliary denominator]\label{rem:fixedT}
For any fixed integer $T\ge1$, put
\[
J_n(T)=\gcd\!\left(
|ca^n-d|,
\lcm(T,a^1-1,\ldots,a^{n-1}-1)
\right).
\]
Since
\[
J_n(T)\le T D_n,
\]
Theorem~\ref{thm:main} also gives $J_n(T)\le e^{\varepsilon n}$ outside a density-zero set for every $\varepsilon>0$.  Thus adjoining any fixed denominator does not alter the density-one exponential escape.  This variant was one motivation for the present formulation, but no application of it is needed for the results above.
\end{remark}

\section{New primes and new powers of old primes}\label{sec:primes}

Corollary~\ref{cor:newpart} counts new prime-power layers.  A classical primitive divisor is a new \emph{prime}: a prime $\ell\nmid a$ dividing $Q_n$ but no $Q_m$ with $0\le m<n$.  Accordingly we split
\[
P_n=P_n^{\mathrm{prim}}P_n^{\mathrm{rec}},
\]
where $P_n^{\mathrm{prim}}$ is the part of $Q_n$ supported on primitive primes and $P_n^{\mathrm{rec}}$ is the product of the new layers of primes that already divide an earlier term.  Thus $Q_n$ has a primitive prime divisor exactly when $P_n^{\mathrm{prim}}>1$.  For example, $2^7-3=5^3$ has $P_7^{\mathrm{prim}}=1$ and $P_7^{\mathrm{rec}}=5^2$.

For an odd prime $\ell\nmid a$ put $r_\ell=\ord_\ell(a)$ and $w_\ell=v_\ell(a^{r_\ell}-1)$.  Since $\ell\nmid r_\ell$, the lifting-the-exponent lemma gives
\begin{equation}\label{eq:LTE}
v_\ell(a^k-1)=w_\ell+v_\ell(k)\qquad(r_\ell\mid k).
\end{equation}
For $N\ge1$ let $j_\ell(N)$ be the least integer $j\ge0$ with $r_\ell\ell^j>N$.

\begin{lemma}[One high valuation per prime]\label{lem:onehigh}
Let $\ell\nmid a$ be an odd prime and let $N\ge1$.  At most one index $0\le n\le N$ satisfies $v_\ell(Q_n)\ge w_\ell+j_\ell(N)$.
\end{lemma}

\begin{proof}
Suppose that $0\le m<n\le N$ both satisfy the inequality.  Then $\ell$ divides $Q_m$ and $Q_n$, so $\ell\nmid c$ (as in the proof of Lemma~\ref{lem:inherited}) and $r_\ell\mid n-m$ by Lemma~\ref{lem:oneocc}.  Since $Q_n-Q_m=ca^m(a^{n-m}-1)$, \eqref{eq:LTE} gives $w_\ell+v_\ell(n-m)\ge w_\ell+j_\ell(N)$.  As $\ell\nmid r_\ell$, it follows that $r_\ell\ell^{j_\ell(N)}\mid n-m$, so $n-m>N$, a contradiction.
\end{proof}

\begin{proposition}[New powers of old primes]\label{prop:rec}
For $N\ge1$ let $\mathcal R_N$ consist of the odd primes $\ell\nmid a$ dividing at least two of $Q_0,\ldots,Q_N$. For each $\ell\in\mathcal R_N$ put
\[
X_\ell(N)=\max\Bigl\{0,\ \max_{0\le n\le N}v_\ell(Q_n)-w_\ell-j_\ell(N)+1\Bigr\}.
\]
Then
\[
\sum_{n\le N}\log P_n^{\mathrm{rec}}\le\sum_{\ell\in\mathcal R_N}X_\ell(N)\log\ell+o(N^2),
\]
Moreover, for each $\ell\in\mathcal R_N$ with $X_\ell(N)>0$, all the layers counted by $X_\ell(N)$ occur at a single index $n\le N$.
\end{proposition}

\begin{proof}
Fix an odd prime $\ell\nmid a$ that divides at least two of $Q_0,\dots,Q_N$, and let $n_\ell$ be the first index with $\ell\mid Q_{n_\ell}$; primes dividing at most one of these terms contribute nothing.  The new layers of $\ell$ at indices $n\le N$ are the exponents at which the running maximum of $v_\ell(Q_n)$ increases, and those above $v_\ell(Q_{n_\ell})$ belong to $P^{\mathrm{rec}}$.  A layer $\ell^e$ that is new at some $n>n_\ell$ has order greater than $n$ by Lemma~\ref{lem:inherited}.  On the other hand $\ell$ itself is old at $n$, so $r_\ell\le n$, and $\ord_{\ell^e}(a)=r_\ell$ whenever $e\le w_\ell$.  Hence every such layer has $e>w_\ell$, and the contribution of $\ell$ is at most
\[
\bigl(j_\ell(N)-1+X_\ell(N)\bigr)\log\ell .
\]
Here $j_\ell(N)\ge1$ because $r_\ell\le N$, and $r_\ell\ell^{j_\ell(N)-1}\le N$ gives $(j_\ell(N)-1)\log\ell\le\log(N/r_\ell)$.

Every such $\ell$ divides $H_{r_\ell}$ with $r_\ell\le N$, by Lemma~\ref{lem:oneocc}.  Writing $\omega_{\mathrm{odd}}(H)$ for the number of distinct odd prime factors of $H$, the total of the first parts is therefore at most
\[
\sum_{r\le N}\omega_{\mathrm{odd}}(H_r)\log\frac Nr .
\]
By Proposition~\ref{prop:Hsmall}, $\omega_{\mathrm{odd}}(H_r)\le\log H_r/\log3=o(r)$.  Since $\sum_{r\le N}r\log(N/r)=O(N^2)$, this sum is $o(N^2)$.  The prime $2$, when $a$ is odd, contributes at most $\max_{n\le N}v_2(Q_n)\log2\le N\log a+O(1)$.  The final assertion is Lemma~\ref{lem:onehigh}.
\end{proof}

\begin{corollary}[Primitive primes under an $\ell$-adic hypothesis]\label{cor:prim}
Suppose that
\begin{equation}\label{eq:hypX}
\sum_{\ell\in\mathcal R_N}X_\ell(N)\log\ell=o(N^2).
\end{equation}
Then
\[
\sum_{n\le N}\log P_n^{\mathrm{prim}}=\frac{\log a}{2}N^2+o(N^2),
\]
and for every $\eta>0$ one has $P_n^{\mathrm{prim}}\ge a^{(1-\eta)n}$ outside a set of natural density zero.  In particular, $Q_n$ has a primitive prime divisor for all $n$ outside a set of density zero.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:rec} and \eqref{eq:hypX}, $\sum_{n\le N}\log P_n^{\mathrm{rec}}=o(N^2)$.  The argument used for \eqref{eq:pointwiseD} shows that $P_n^{\mathrm{rec}}\le e^{\varepsilon n}$ outside a density-zero set for every $\varepsilon>0$.  Combining this with Corollary~\ref{cor:newpart} and $P_n^{\mathrm{prim}}=P_n/P_n^{\mathrm{rec}}$ gives both statements.
\end{proof}

\begin{remark}[Meaning of the hypothesis]\label{rem:hypX}
Only recurrent primes enter \eqref{eq:hypX}; high valuations at primes occurring in a single term are not charged, since all those layers are primitive. Roughly, $X_\ell(N)>0$ means that the $\ell$-adic solution of $ca^x=d$ in its residue class is approximated by an integer $n\le N$ to more $\ell$-adic digits than the trivial count, and by Lemma~\ref{lem:onehigh} this can happen at only one index per prime.  For each fixed $\ell$, $p$-adic lower bounds for linear forms in logarithms give $v_\ell(Q_n)=O_\ell(\log n)$, but not with enough uniformity in $\ell$ to imply \eqref{eq:hypX}.  We do not know how to prove \eqref{eq:hypX}.
\end{remark}

The splitting can be computed without factorisation.  Removing from $|Q_n|$ its base primes and then the full powers of the primes dividing $D_n$ leaves exactly $P_n^{\mathrm{prim}}$.  Table~\ref{tab:prim} reports rounded logarithmic shares and exact exceptional indices for several sequences.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrccl@{}}
\toprule
sequence & $N$ & old layers & new powers of old primes & $n\le N$ with $P_n^{\mathrm{prim}}=1$\\
\midrule
$2^n-3$ & $500$ & $0.01908$ & $0.00046$ & $7$\\
$3^n-2$ & $400$ & $0.01427$ & $0.00023$ & none\\
$5\cdot2^n-3$ & $400$ & $0.02582$ & $0.00042$ & none\\
$2^n-5$ & $500$ & $0.01946$ & $0.00033$ & $3,5$\\
$2\cdot3^n-1$ & $400$ & $0.01420$ & $0.00032$ & none\\
$10^n-7$ & $300$ & $0.00847$ & $0.00012$ & $1$\\
\bottomrule
\end{tabular}
\caption{Shares of $\sum_{n\le N}\log|Q_n|$ carried by $D_n$ and by $P_n^{\mathrm{rec}}$ (over $1\le n\le N$ with $|Q_n|>1$), and the indices without a primitive prime divisor.  The exceptions are $2^7-3=5^3$, $2^3-5=3$, $2^5-5=3^3$ and $10-7=3$, whose primes already divide $2^3-3$, $2-5$ and $1-7$.}
\label{tab:prim}
\end{table}

In every case the new powers of old primes carry a very small share, and a primitive prime divisor exists for every $n\le N$ with $|Q_n|>1$ apart from a few small indices.  This is consistent with the expectation that all but finitely many terms have a primitive prime divisor.

\section{Concluding remarks}\label{sec:concl}

The proof gives a density-one theorem rather than an all-but-finitely-many theorem.  This distinction is substantial: the Corvaja--Zannier estimate controls the average inherited logarithmic mass after amortization, but it does not exclude isolated large inherited parts.  For example, an exact computation for $2^n-3$ over $3\le n\le300$ gives
\[
\frac{\sum_{n=3}^{300}\log L_n}{\sum_{n=3}^{300}\log(2^n-3)}\approx0.02754,
\]
yet $\max_{3\le n\le300}\log L_n/\log(2^n-3)\approx0.3603$ (attained at $n=19$).  Thus the average smallness can coexist with isolated comparatively large inherited parts.  The argument is also ineffective.

Three natural questions remain.  First, can one make the exceptional set quantitative, even for a specific sequence such as $2^n-3$?  Second, for which shifted exponentials can the density-zero exceptional set be shown finite?  Third, can the $\ell$-adic hypothesis \eqref{eq:hypX} be proved, which would upgrade the result to genuine primitive prime divisors?  The first two would require information beyond the qualitative $o(r)$ generalized-gcd estimate used here; the third is a question about uniform $\ell$-adic approximation.

\section*{Data availability}
The included script \texttt{layers.py} computes the prime-power decomposition using integer gcds and checks the inherited part against the least common multiple of earlier terms after removing base primes. The table reports rounded ratios of logarithmic sums. The script requires only Python's standard library.
The supplementary folder \texttt{October\_checks} preserves the original recurrence and independent factorisation checks.
\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}